\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,textwidth=152mm,hcentering,top=26mm,bottom=28mm,headsep=6mm]{geometry}
\usepackage{microtype}
\AtBeginDocument{\begingroup\footnotesize\fontencoding{OT1}\selectfont\endgroup}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Banach space with the Radon--Nikod\'ym property and no equivalent strictly convex norm},
 pdfauthor={Samir Hamad},
 pdfsubject={Renormings of Banach spaces with the Radon--Nikod\'ym property}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal F}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spn}{span}

\title[The Radon--Nikod\'ym property and strictly convex renormings]
{A Banach space with the Radon--Nikod\'ym property and no
equivalent strictly convex norm}

\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{13 December 2026}

\subjclass[2020]{Primary 46B22, 46B03; Secondary 46B20, 46B09}
\keywords{Radon--Nikod\'ym property, strictly convex renorming,
Kadec--Klee property, locally uniformly rotund norm, martingale}

\begin{document}

\begin{abstract}
We propose a construction of a Banach space with the
Radon--Nikod\'ym property which admits no equivalent strictly
convex norm. In fact, for every equivalent norm there is a
norm-one functional which attains its norm at all the terms of
a separated sequence and at its weak limit. Thus the space
admits no equivalent norm with the Kadec--Klee property either.
\end{abstract}
\maketitle

\section{Introduction}

All Banach spaces considered in this paper are real. We denote
the closed unit ball and the unit sphere of a Banach space $X$
by $B_X$ and $S_X$, respectively. Recall that $X$ has the
Radon--Nikod\'ym property, shortly the RNP, if every nonempty
bounded closed convex subset of $X$ has slices of arbitrarily
small diameter. We refer to \cite[Chapter~2]{pis} for this and
other characterizations of the RNP.

In connection with the study of norm attaining operators on
$L_1[0,1]$, Uhl \cite[p.~299]{uhl} mentions a question of
Diestel asking whether every Banach space with the RNP admits
an equivalent strictly convex norm. For dual spaces the answer
is affirmative. In fact, by a result of Fabian and Godefroy
\cite[Theorem~2(iii)]{fg}, every dual space with the RNP admits
an equivalent locally uniformly rotund norm. Clearly the same
holds for every subspace of such a space.

Orihuela \cite[Question~5]{ori} asks whether a Banach space with
the RNP admits an equivalent Kadec norm and whether it admits
an equivalent strictly convex norm. Recall that a norm is
\emph{Kadec} if the weak and the norm topologies coincide on the
unit sphere. If we only require that every sequence in $S_X$
converging weakly to a point of $S_X$ converges in norm, we say
that the norm has the \emph{Kadec--Klee property}. The question
for the latter property is also raised in
\cite[Section~14, (Q1)]{ah}.

We give a single example in ZFC answering all these questions.
For a norm $N$ we denote its dual norm by $N^*$.

\begin{theorem}\label{thm:main}
There is a Banach space $X$ with the Radon--Nikod\'ym property
such that for every equivalent norm $N$ on $X$ there are
$f\in X^*$, $x\in X$ and a sequence $(x_n)$ in $X$ satisfying
\[
  N^*(f)=1,\qquad f(x)=N(x)=f(x_n)=N(x_n)=1
  \qquad(n\in\N),
\]
and
\[
  x_n\rightharpoonup x,\qquad
  \inf_{n\ne m} N(x_n-x_m)>0.
\]
\end{theorem}

Since $f$ takes the value one on the segment joining $x$ to
$x_n$, this segment lies in the unit sphere of $(X,N)$. Hence
$X$ admits neither an equivalent strictly convex norm nor an
equivalent norm with the Kadec--Klee property. This also gives a negative answer to the question
concerning locally uniformly rotund renormings in
\cite[Section~14, (Q1)]{ah}.

Let us briefly describe the construction. We associate with each
$v$ in a partially ordered set $V$ a vector $e_v$ and a countable
set $S_v$ consisting of all the predecessors of $v$, including
$v$ itself. Given $t\in V$ and $f\in X^*$, we will have
\[
                         f(e_v)=f(e_t)
\]
whenever $t$ is an immediate predecessor of $v$ and
$S_v\setminus S_t$ misses a certain countable set depending on
$t$ and $f$. We will arrange this equality
simultaneously for a sequence of different $t$'s and their
respective norming functionals. We use this in
Section~\ref{sec:norms} to find a vector $e_v$ at which a
suitable supremum is attained.

For the proof of the RNP we will use the order in both
directions. The closed linear span of the vectors indexed by $S_v$
is reflexive. On the other hand, keeping all the indices $u$ for
which $v\in S_u$ gives a contractive projection $P_v$. We will
first prove convergence of bounded martingales after applying
any one of these projections. The passage to the whole space
is carried out in Section~\ref{sec:proof}.

\section{The construction}\label{sec:construction}

Let $\omega_1$ and $\omega_2$ be the initial ordinals of
cardinality $\aleph_1$ and $\aleph_2$, respectively. We construct
a set $V$ in $\omega_1$ steps. With each $v\in V$ we associate
two countable ordinals $b(v)$ and $r(v)$ and two countable sets
$p(v)$ and $S_v$. Here and below countable sets may be finite.

Suppose that all the vertices $t$ with $b(t)<\alpha$ have been
constructed, where $\alpha<\omega_1$. Let $\rho<\omega_1$ and let
$P$ be any countable set of these vertices such that $r(t)>\rho$
for every $t\in P$ and the sets $S_t$, $t\in P$, are pairwise
disjoint. For each $\xi<\omega_2$ we take a new vertex
$v=(\alpha,\rho,P,\xi)$ and put
\[
  b(v)=\alpha,\qquad r(v)=\rho,\qquad p(v)=P,\qquad
  S_v=\{v\}\cup\bigcup_{t\in P}S_t.
\]
We do this for every such $\rho$ and $P$. In particular, we
allow $P=\varnothing$ at every step. Since the supremum of
countably many countable ordinals is countable, any countable
family of vertices of $V$ occurs before some common step.

We write $u\preceq v$ if $u\in S_v$. This defines a partial order
on $V$ and $p(v)$ is the set of immediate predecessors of $v$.
Notice that
\begin{equation}\label{eq:orders}
 u\prec v\quad\Longrightarrow\quad b(u)<b(v)
                  \quad\text{and}\quad r(u)>r(v).
\end{equation}
For $u\preceq v$ there is a unique finite sequence
$u=t_0,\ldots,t_k=v$ such that $t_i\in p(t_{i+1})$ for $i<k$.
Indeed, going down from $v$, there is at most one $t\in p(v)$
with $u\in S_t$, and at each step $b$ decreases. In particular,
if $s,t\in S_v$ are incomparable, then $S_s\cap S_t=\varnothing$.
The assumption that $s$ and $t$ belong to the same $S_v$ is
important here.

For $v\in V$ denote by $e_v$ the corresponding unit vector of
$c_{00}(V)$. Consider the following two families of vectors, where
in both cases $m\in\N$ and $\sum_{i=1}^m a_i^2\le1$.
\begin{enumerate}
\item[(i)] $\displaystyle\sum_{i=1}^m a_i e_{v_i}$, where the sets
$S_{v_i}$ are pairwise disjoint.
\item[(ii)] $\displaystyle\sum_{i=1}^m a_i(e_{v_i}-e_t)$, where
$t\in p(v_i)$ for all $i$ and the sets $S_{v_i}\setminus S_t$
are pairwise disjoint.
\end{enumerate}
We denote the union of the two families by $\mathcal A$ and put
\[
 \|x\|=\inf\left\{\sum_{j=1}^k|\lambda_j|:
       x=\sum_{j=1}^k\lambda_j z_j,\quad z_j\in\mathcal A,\quad
       k\in\N\right\}.
\]
For $a\in V$ define $h_a$ on $c_{00}(V)$ by
\[
                    h_a(e_v)=\one_{\{a\in S_v\}} .
\]
In (i) at most one summand has a nonzero image under $h_a$.
The same is true in (ii), since for $a\in S_t$ all the differences
vanish under $h_a$. Hence $|h_a(x)|\le\|x\|$. If $x\ne0$, take a
maximal element $a$ of $\supp x$. Then $h_a(x)$ is the coefficient
of $e_a$ in $x$. This shows that $\|\cdot\|$ is a norm. We denote
the completion by $X$. Clearly $\|e_v\|=\|h_v\|=1$ for every $v$.
Already the vectors corresponding to the vertices with $p(v)=
\varnothing$ form an uncountable $1$-separated set.

For $D\subset V$ put
\[
 X[D]=\overline{\spn}\{e_v:v\in D\},\qquad S(D)=\bigcup_{v\in D}S_v.
\]
We say that $D$ is \emph{hereditary} if $S(D)=D$. Given a function
$g:D\to\R$ on a hereditary set $D$, put
\begin{align*}
 A_D(g)&=\sup\left(\sum_{i=1}^m|g(v_i)|^2\right)^{1/2},\\
 B_D(g)&=\sup\left(\sum_{i=1}^m|g(v_i)-g(t)|^2\right)^{1/2},
\end{align*}
where the suprema are taken over the choices of vertices in $D$
as in (i) and (ii), respectively. We take empty suprema of
nonnegative quantities to be zero. We identify a functional
$f\in X^*$ with the function $v\mapsto f(e_v)$ whenever convenient.
By the definition of the norm, $g:V\to\R$ gives rise to a bounded
linear functional if and only if both suprema are finite, in
which case
\begin{equation}\label{eq:dual}
                 \|g\|=\max\{A_V(g),B_V(g)\}.
\end{equation}

\section{Equivalent norms on \texorpdfstring{$X$}{X}}\label{sec:norms}

\begin{lemma}\label{lem:countable}
Let $t\in V$ and $f\in X^*$. There is a countable set
$B(t,f)\subset V\setminus S_t$ such that
\[
 f(e_v)=f(e_t)
 \quad\text{whenever}\quad t\in p(v)\ \text{and}\
 (S_v\setminus S_t)\cap B(t,f)=\varnothing .
\]
\end{lemma}

\begin{proof}
Fix $k\in\N$. Among the $v$ with $t\in p(v)$ and
$|f(e_v)-f(e_t)|\ge1/k$ choose a maximal family for which
the sets $S_v\setminus S_t$ are pairwise disjoint. By
\eqref{eq:dual} every such family has at most $k^2\|f\|^2$
members. Take the union of the sets $S_v\setminus S_t$ for the
vertices so obtained and then take the union over $k$. The
assertion follows from maximality.
\end{proof}

\begin{proposition}\label{prop:face}
For every equivalent norm $N$ on $X$ there are $f$, $x$ and
$(x_n)$ as in Theorem~\ref{thm:main}.
\end{proposition}

\begin{proof}
Choose $c,C>0$ such that $c\|\cdot\|\le N\le C\|\cdot\|$.
For every $t\in V$ choose $f_t$ with $N^*(f_t)=1$ and
$f_t(e_t)=N(e_t)$, and put $B_t=B(t,f_t)$. For $\beta<\omega_1$
and $A\subset V$ with $|A|\le\aleph_1$ let
\[
 L(\beta,A)=\sup\{N(e_t):r(t)\ge\beta,\ S_t\cap A=\varnothing\},
 \qquad M=\inf_{\beta,A}L(\beta,A).
\]
Considering vertices with no predecessors we see that
$c\le M\le C$. Moreover, $M=L(\beta,A)$ for some $\beta$ and $A$.
Indeed, if $L(\beta_j,A_j)\to M$, we may take
$\beta=\sup_j\beta_j$ and $A=\bigcup_j A_j$. Thus
\begin{equation}\label{eq:stable}
 L(\gamma,D)=M\quad
 (\beta\le\gamma<\omega_1,\ A\subseteq D\subseteq V,\
 |D|\le\aleph_1).
\end{equation}

We claim that there is a sequence $(t_n)$ such that
\begin{align}
 &r(t_n)\ge\beta+2,\qquad N(e_{t_n})>M-1/n,\qquad
 S_{t_n}\cap A=\varnothing,\label{eq:large}\\
 &S_{t_i}\cap(S_{t_j}\cup B_{t_j})=\varnothing
                                      \qquad(i\ne j).\label{eq:free}
\end{align}
To see this, choose $t_{\xi,n}$ for $\xi<\omega_2$ and $n\ge1$
in lexicographical order, satisfying \eqref{eq:large} with
$t_{\xi,n}$ in place of $t_n$. At each step we also require that
$S_{t_{\xi,n}}$ be disjoint from all $S_t$ and $B_t$ for the
previously chosen $t$. This is possible by \eqref{eq:stable},
since at most $\aleph_1$ countable sets have to be avoided.
Write
\[
 U_\xi=\bigcup_{n\ge1} S_{t_{\xi,n}},\qquad
 W_\xi=\bigcup_{n\ge1} B_{t_{\xi,n}} .
\]
If $\eta<\xi$, then $U_\xi\cap W_\eta=\varnothing$. Conversely,
for fixed $\xi$ there are at most countably many $\eta<\xi$
with $U_\eta\cap W_\xi\ne\varnothing$, as the $U_\eta$ are
pairwise disjoint. Assign to each $\xi<\omega_2$, in increasing
order, a colour in $\omega_1$ different from those assigned to
these $\eta$. Take distinct $\xi_n$ of the same colour and put
$t_n=t_{\xi_n,n}$. This proves the claim.

Choose a vertex $v$ of rank $\beta+1$ with
$p(v)=\{t_n:n\ge1\}$ and $v\notin A\cup\bigcup_n B_{t_n}$.
Such a choice is possible since we have $\aleph_2$ copies of
each admissible family at any stage following all its members.
By \eqref{eq:large} we have $S_v\cap A=\varnothing$ and hence
$N(e_v)\le M$. On the other hand, \eqref{eq:free} and
Lemma~\ref{lem:countable} give
\[
              f_{t_n}(e_v)=f_{t_n}(e_{t_n})>M-1/n
              \qquad(n\in\N).
\]
Consequently $N(e_v)=M$.

We now use the fact that $r(v)>\beta$. Choose distinct vertices
$u_n\notin A\cup B_v$ of rank $\beta$ with $p(u_n)=\{v\}$.
Then $S_{u_n}=S_v\cup\{u_n\}$ and
\[
           M=f_v(e_v)=f_v(e_{u_n})\le N(e_{u_n})\le M.
\]
Since the sets $S_{u_n}\setminus S_v$ are pairwise disjoint,
\eqref{eq:dual} yields
\[
    \sum_{n=1}^{\infty}|g(e_{u_n})-g(e_v)|^2\le\|g\|^2
                          \qquad(g\in X^*).
\]
It follows that $e_{u_n}\rightharpoonup e_v$. For $m\ne n$ we
have $h_{u_n}(e_{u_n}-e_{u_m})=1$. Thus it suffices to take
$f=f_v$, $x=e_v/M$ and $x_n=e_{u_n}/M$, since then
$N(x_n-x_m)\ge c/M$ for $m\ne n$.
\end{proof}

\section{Hereditary subsets of \texorpdfstring{$V$}{V}}\label{sec:hereditary}

We will need to extend a function defined on a hereditary subset
$D$ of $V$ in such a way that its extension vanishes at $v$
whenever the function vanishes on $D\cap S_v$. For this purpose
we consider the maximal elements of $D\cap S_v$.

\begin{lemma}\label{lem:extension}
Let $D\subseteq V$ be hereditary and suppose that $g:D\to\R$
satisfies $A_D(g)\le a$ and $B_D(g)\le b$. There is a functional
$G\in X^*$ such that $G(e_v)=g(v)$ for $v\in D$,
$\|G\|\le(a^2+b^2)^{1/2}$ and
\[
           G(e_v)=0\quad\text{if}\quad g|_{D\cap S_v}=0.
\]
\end{lemma}

\begin{proof}
Denote the set of maximal elements of $D\cap S_v$ by $L(v)$.
Every element of $D\cap S_v$ is below some element of $L(v)$
by \eqref{eq:orders}. Put $g^\pm=\max\{\pm g,0\}$ and define
\[
       G(e_v)=\sup_{u\in L(v)}g^+(u)-\sup_{u\in L(v)}g^-(u).
\]
If $v\in D$, then $L(v)=\{v\}$. Moreover,
$|G(e_v)|\le\sup_{u\in L(v)}|g(u)|$, whence $A_V(G)\le a$.
Indeed, for pairwise disjoint $S_{v_i}$ any choices
$u_i\in L(v_i)$ give pairwise disjoint $S_{u_i}$, omitting
the indices for which $L(v_i)$ is empty.

Let $t\in p(v_i)$ for $1\le i\le m$ and assume that the sets
$S_{v_i}\setminus S_t$ are pairwise disjoint. For the indices
with $v_i\in D$ we have $t\in D$ as well, so that
\[
      \sum_{v_i\in D}|G(e_{v_i})-G(e_t)|^2\le b^2.
\]
If $v_i\notin D$, we have $L(t)\subseteq L(v_i)$. In fact, the
only element of $S_{v_i}\setminus S_t$ which can be above an
element of $S_t$ is $v_i$ itself, since $t\in p(v_i)$. Furthermore,
$S_u\subseteq S_{v_i}\setminus S_t$ for each
$u\in L(v_i)\setminus L(t)$. In passing from $L(t)$ to $L(v_i)$
each of the two suprema in the definition of $G$ increases by
a number between zero and
\[
               q_i=\sup_{u\in L(v_i)\setminus L(t)}|g(u)|.
\]
Consequently $|G(e_{v_i})-G(e_t)|\le q_i$. As before, disjointness
gives $\sum_{v_i\notin D}q_i^2\le a^2$. The assertion follows
from \eqref{eq:dual}.
\end{proof}

We give three applications of Lemma~\ref{lem:extension}. The
first one concerns the subspace generated by the predecessors
of finitely many vertices.

\begin{proposition}\label{prop:reflexive}
For each finite set $F\subset V$ the space $X[S(F)]$ is reflexive.
\end{proposition}

\begin{proof}
Put $D=S(F)$ and $m=|F|$. For each $t\in D$ there are at most
$m$ vertices $u\in D$ with $t\in p(u)$. Indeed, in each $S_v$,
$v\in F$, there is at most one such $u$, by uniqueness of the
path from $t$ to $v$.

For $H\subseteq V$ denote by $Z(H)$ the completion of $c_{00}(H)$
for the norm obtained by using only the vectors in (i) with
indices in $H$. If $A_D(g)\le1$, then $|g(t)|\le1$ for every
$t\in D$ and, by the preceding observation, $B_D(g)\le2\sqrt m$.
Lemma~\ref{lem:extension} now yields
\[
       \|x\|\le\|x\|_{Z(D)}\le\sqrt{1+4m}\,\|x\|
                      \qquad(x\in c_{00}(D)),
\]
since the dual unit ball of $Z(D)$ consists of the functions
with $A_D(g)\le1$.

For each $v\in V$ we have the isometric identification
\[
       Z(S_v)=\R e_v\oplus_1
             \left(\bigoplus_{t\in p(v)} Z(S_t)\right)_{\ell_2}.
\]
Indeed, a family as in (i) contained in $S_v$ and containing
$v$ is a singleton. Otherwise it is the union of such families
chosen independently in the sets $S_t$, $t\in p(v)$. Hence
\[
 A_{S_v}(g)=\max\left\{|g(v)|,
                   \left(\sum_{t\in p(v)}A_{S_t}(g)^2\right)^{1/2}
                   \right\}.
\]
It follows by induction on $b(v)$ that $Z(S_v)$ is reflexive.

Finally, if $H\subseteq D$, then $Z(H)$ embeds isometrically
into $Z(D)$ and the corresponding coordinate projection is
contractive. This follows by deleting terms in (i). Partition
$D$ into finitely many disjoint sets, each contained in one
of the sets $S_v$, $v\in F$. The corresponding subspaces of
$Z(D)$ are reflexive by the above and their direct sum is
$Z(D)$. This proves the proposition.
\end{proof}

\begin{lemma}\label{lem:finite}
Let $O$ be a hereditary subset of $V$, let $F\subset V$ be finite
and let $f\in B_{X^*}$ vanish on $X[O]$. There are a finite set
$J\subseteq S(F)\setminus O$ and a functional $G\in X^*$ with
$\|G\|\le4$ such that
\[
 G(e_v)=f(e_v)\quad(v\in F),\qquad
 G(e_v)=0\quad(S_v\cap J=\varnothing).
\]
In particular, $G$ vanishes on $X[O]$.
\end{lemma}

\begin{proof}
We may assume $m=|F|\ge1$. Write $D=S(F)$. We first observe
that for each $\eta>0$ the set
\[
                 \{u\in D:|f(e_u)|>\eta\}
\]
is finite. Otherwise, some $S_v$, $v\in F$, would contain
infinitely many such $u$. By Ramsey's theorem we could choose
an infinite subset consisting of pairwise comparable or pairwise
incomparable vertices. The former is impossible by
\eqref{eq:orders}. In the latter case the corresponding $S_u$
would be pairwise disjoint, contradicting $A_V(f)\le1$.

Take
\[
       J=(F\setminus O)\cup\{u\in D:|f(e_u)|>1/\sqrt m\}
\]
and put $g(u)=f(e_u)$ for $u\in J$ and $g(u)=0$ for
$u\in D\setminus J$. Then $A_D(g)\le1$. In computing $B_D(g)$
there are at most $m$ terms for any fixed $t$, as observed in the
proof of Proposition~\ref{prop:reflexive}. Each difference changes
by at most $2/\sqrt m$ when $f$ is replaced by $g$. Thus
$B_D(g)\le1+\sqrt m\,2/\sqrt m=3$. The extension given by
Lemma~\ref{lem:extension} has norm at most $\sqrt{10}$ and
satisfies both requirements.
\end{proof}

\begin{lemma}\label{lem:common}
Let $D_1,\ldots,D_k$ be hereditary subsets of $V$ and let
$G_1,\ldots,G_k\in X^*$ with $\|G_j\|\le4$. Suppose that
$G_i(e_v)=G_j(e_v)$ whenever $v\in D_i\cap D_j$. Then there
exists $G\in X^*$ such that
\[
        G|_{X[D_j]}=G_j|_{X[D_j]}\quad(1\le j\le k),
              \qquad \|G\|\le4\sqrt{2k}.
\]
\end{lemma}

\begin{proof}
Define $g$ on $D=\bigcup_{j=1}^kD_j$ by $g(v)=G_j(e_v)$ for
$v\in D_j$. In either of the families (i) and (ii) in $D$ assign
each $v_i$ to one of the $D_j$ containing it. In (ii) the common
predecessor $t$ belongs to each of the sets used. In either
case the sum of the squares corresponding to the indices assigned
to $D_j$ is at most $\|G_j\|^2$. Thus $A_D(g),B_D(g)\le4\sqrt k$
and Lemma~\ref{lem:extension} applies.
\end{proof}

\section{A family of projections}\label{sec:projections}

Fix $a\in V$ and put $T_a=\{v\in V:a\in S_v\}$. The formula
\[
                    P_a e_v=\one_{T_a}(v)e_v
\]
defines a contractive projection of $X$ onto $X[T_a]$. Indeed,
in (i) at most one term is retained. For a vector in (ii) the
projection is the identity if $a\in S_t$. Otherwise at most one
of the sets $S_{v_i}\setminus S_t$ contains $a$ and the image
is either zero or $a_i e_{v_i}$ for some $i$. Clearly the
projections $P_a$, $a\in V$, commute.

For the remainder of the paper let $(\F_n)$ be any increasing
sequence of finite $\sigma$-algebras on a probability space
$(\Omega,\F,\mathbb P)$. We write $\E_n$ for the conditional
expectation with respect to $\F_n$.

\begin{lemma}\label{lem:projection}
Suppose that $(M_n)$ is a martingale with respect to $(\F_n)$
and that $(M_n)$ is bounded in $L^\infty(X)$. Then $(P_a M_n)$
converges in $L^1(X)$ for every $a\in V$.
\end{lemma}

\begin{proof}
Fix $a\in V$ and write $T=T_a$. For each $v\in T\setminus\{a\}$
there is a unique element $\pi(v)$ of $p(v)\cap T$. Let
\[
             d_a=e_a,\qquad d_v=e_v-e_{\pi(v)}
                           \quad(v\in T\setminus\{a\}).
\]
Then $e_v$ is the sum of the $d_u$ along the path from $a$ to
$v$, including its endpoints. Also $h_u(d_v)=\one_{\{u=v\}}$
for $u,v\in T$, since the elements of $S_v\cap T$ are precisely
the vertices on this path.

If $H\subseteq T$ contains the path from $a$ to each of its
vertices, put $Q_H d_v=\one_H(v)d_v$ on the algebraic span of
the $d_v$, $v\in T$. The images of the vectors in $\mathcal A$
under $P_a$ belong to the convex hull of $0$, the vectors
$\pm e_v$, $v\in T$, and the sums
\begin{equation}\label{eq:siblings}
 \sum_{i=1}^m a_i d_{v_i},\qquad
 \sum_{i=1}^m a_i^2\le1,\qquad \pi(v_i)=t\quad(1\le i\le m),
\end{equation}
where the sets $S_{v_i}\setminus S_t$ are pairwise disjoint.
Conversely all these generators belong to $P_a\mathcal A$.
The map $Q_H$ shortens a path or sends it to zero, and deletes
terms in \eqref{eq:siblings}. Hence $Q_HP_a$ maps every vector
in $\mathcal A$ into $B_X$ and is contractive on $c_{00}(V)$.
It follows that $Q_H$ extends to a contractive projection on
$X[T]$.

Since all the $\F_n$ are finite, we can choose a countable
$H\subseteq T$ as above such that all the $P_a M_n$ take values
in $Y=X[H]$ almost surely. Indeed, approximate the countably many
values by finite linear combinations of the $e_v$, $v\in T$,
and include the paths to all vertices occurring in these
approximations. Applying $Q_HP_a$ to $\mathcal A$ shows that
$B_Y$ is the closed convex hull of the generators just described
with indices in $H$. If $H_j$ are increasing finite subsets of
$H$ containing the paths to all their vertices and exhausting
$H$, then $Q_{H_j}y\to y$ in norm for all $y\in Y$, by density
and contractivity. In particular, the $h_u$, $u\in H$, separate
the points of $Y$.

We claim that $B_Y$ is compact for the topology of pointwise
convergence on these functionals. Add to the set of generators
of $B_Y$ all the infinite sums allowed in \eqref{eq:siblings}.
They converge in norm since the norm of each tail is bounded by
the $\ell_2$-norm of the corresponding coefficients. Denote the
resulting set by $K$ and identify it with its image in
$[-1,1]^H$.

To see that $K$ is compact, consider a coordinatewise convergent
sequence in $K$. Passing to a subsequence, we may suppose that
we have paths with a fixed sign or sums as in
\eqref{eq:siblings}, allowing infinite sums and zero. In the
first case the nonzero coordinates of the limit form an initial
part of a path. This path is finite, since $r$ decreases strictly
along it. In the second case, if the limit has a nonzero
coordinate at $u$, then the common predecessor is eventually
$\pi(u)$. Every finite subset of the support of the limit occurs
in the supports of all sufficiently late terms. Thus the
disjointness condition is satisfied and the sum of the squares
of the coefficients is at most one. This proves the compactness
of $K$ since $H$ is countable.

The identity map from $K$ into $Y$ with its norm topology is
Borel measurable. Indeed, it is the pointwise norm limit of the
continuous maps $Q_{H_j}|_K$. Since $Y$ is separable, the
Bochner integral
\[
                       \int_K y\,d\mu(y)
\]
exists and belongs to $B_Y$ for every Borel probability measure
$\mu$ on $K$. The coordinates of these integrals form a compact
set, as the probability measures on $K$ are weak$^*$ compact in
$C(K)^*$ and each $h_u|_K$ is continuous. This set contains the
coordinates of every finite convex combination of elements of
$K$, and therefore of every element of $B_Y$. This proves the
claim.

By scalar martingale convergence, almost surely $h_u(P_aM_n)$
converges for all $u\in H$ simultaneously. Applying the claim
to a fixed multiple of $B_Y$, we obtain a bounded $Y$-valued
function $Z$ having these limits as its coordinates. It is
strongly measurable with respect to $\sigma(\bigcup_n\F_n)$,
as follows by considering $Q_{H_j}Z$. By bounded convergence
$h_u(P_aM_n)=\E_n h_u(Z)$ for each $u\in H$. Consequently
$P_aM_n=\E_n Z$, which converges to $Z$ in $L^1(Y)$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

We will use two observations concerning bounded martingales.
The first one holds in an arbitrary Banach space.

\begin{lemma}\label{lem:distance}
Let $(M_n)$ be an $X$-valued martingale for $(\F_n)$ which is
bounded in $L^\infty(X)$. Suppose that
\[
           \Delta=\lim_{n\to\infty}\sup_{p,q\ge n}
                       \E\|M_p-M_q\|>0.
\]
Then for every closed reflexive subspace $Y$ of $X$ and every
$n\in\N$ there exists $\ell>n$ with
\[
                  \E\dist(M_\ell-M_n,Y)>\Delta/4 .
\]
\end{lemma}

\begin{proof}
Suppose otherwise and fix such $Y$ and $n$. Let
$K=\sup_m\|M_m\|_{L^\infty(X)}$. Since $\F_m$ is finite, for
each $m>n$ we can choose a simple $Y$-valued function $Z_m$
satisfying
\[
       \E\|M_m-M_n-Z_m\|\le\Delta/4+1/m,\qquad
       \|Z_m\|_{L^\infty(Y)}\le4K+1 .
\]
Indeed, on each atom of $\F_m$ we approximate $M_m-M_n$ in $Y$
up to its distance from $Y$ plus $1/m$. By reflexivity of
$L^2(Y)$, a subsequence of $(Z_m)$ converges weakly to some $Z$
in $L^2(Y)$. Fix $q\ge n$. Taking conditional expectations for
$m\ge q$, $m>n$, gives
\[
               \E\|M_q-M_n-\E_q Z_m\|\le\Delta/4+1/m.
\]
Since the $L^1(X)$-norm is weakly lower semicontinuous on
$L^2(X)$, we get $\E\|M_q-M_n-\E_q Z\|\le\Delta/4$. Now
$(\E_q Z)$ converges in $L^1(Y)$, as is easily seen by
approximating $Z$ by simple functions and using scalar martingale
convergence. Hence $\Delta\le\Delta/2$, a contradiction.
\end{proof}

The second observation will allow us to avoid any prescribed
finite set of vertices in approximating the differences $M_q-M_p$.

\begin{lemma}\label{lem:avoid}
Let $(M_n)$ be as in Lemma~\ref{lem:projection}. Given a finite
set $J\subset V$ and $\varepsilon>0$, there is $n\in\N$ such that
for all $q\ge p\ge n$ there is an $\F_q$-measurable simple
function $y$ with values in $c_{00}(V)$ for which
\[
      \E\|M_q-M_p-y\|<\varepsilon,\qquad
      S(\supp y(\omega))\cap J=\varnothing\quad(\omega\in\Omega).
\]
\end{lemma}

\begin{proof}
Put $R_J=\prod_{a\in J}(\Id-P_a)$, where $R_\varnothing=\Id$.
Since the projections commute, $R_J e_v=e_v$ if
$S_v\cap J=\varnothing$ and $R_J e_v=0$ otherwise.
By Lemma~\ref{lem:projection}, $((\Id-R_J)M_n)$ converges in
$L^1(X)$. Indeed, each term in the expansion of $\Id-R_J$ is,
up to sign, a product of finitely many projections with at least
one factor. Choose $n$ such that
\[
       \E\|(\Id-R_J)(M_q-M_p)\|<\varepsilon/2
                                 \qquad(q\ge p\ge n).
\]
It suffices to approximate $R_J(M_q-M_p)$ to within
$\varepsilon/2$ on each atom of $\F_q$ by a finite linear
combination of the $e_v$ with $S_v\cap J=\varnothing$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
In view of Proposition~\ref{prop:face}, it remains to show that
$X$ has the RNP. We will first prove that every $X$-valued
martingale $(M_n)$ with respect to $(\F_n)$ such that
$K=\sup_n\|M_n\|_{L^\infty(X)}<\infty$ converges in $L^1(X)$.

Assume that this fails and let $\delta=\Delta/4>0$, where
$\Delta$ is as in Lemma~\ref{lem:distance}. We will choose
\[
                 n_1<\ell_1<n_2<\ell_2<\dots
\]
and consider the two differences
\[
          d_j=M_{\ell_j}-M_{n_j},\qquad
          w_j=M_{n_{j+1}}-M_{\ell_j}.
\]
The reason for considering $w_j$ as well is that we will need
to estimate the norm of the sum of the differences. While the
sum of the $d_j$ need not telescope, we can choose a functional
at time $\ell_j$ without knowing $n_{j+1}$, and its expected
value on $w_j$ will be zero.

Let $\varepsilon_j=2^{-j}$. Set $O_0=\varnothing$ and $n_1=1$.
Suppose that $n_j$ has been chosen and that we have obtained
finite sets $J_1,\ldots,J_{j-1}$ and a set $O_{j-1}$ which is a
finite union of sets of the form $S_v$. We require that $n_j$
satisfy the conclusion of Lemma~\ref{lem:avoid} for
$J=\bigcup_{i<j}J_i$ and $\varepsilon=\varepsilon_j$. This
holds for $j=1$ by density.

By Proposition~\ref{prop:reflexive} and Lemma~\ref{lem:distance}
we may choose $\ell_j>n_j$ such that
\[
                \E\dist(d_j,X[O_{j-1}])>\delta.
\]
Let $y_j$ be the simple function given by Lemma~\ref{lem:avoid}
for $p=n_j$ and $q=\ell_j$. Write
\[
             F_j=\bigcup_{\omega\in\Omega}\supp y_j(\omega).
\]
Then $F_j$ is finite and
\begin{equation}\label{eq:first}
       \E\|d_j-y_j\|<\varepsilon_j,\qquad
       S(F_j)\cap\bigcup_{i<j}J_i=\varnothing .
\end{equation}

On each atom of $\F_{\ell_j}$ choose a functional $f_j\in B_{X^*}$
which vanishes on $X[O_{j-1}]$ and satisfies
\[
                     f_j(y_j)=\dist(y_j,X[O_{j-1}]).
\]
Apply Lemma~\ref{lem:finite} on this atom with $O=O_{j-1}$ and
$F=F_j$. Taking the union of the finitely many sets given by the
lemma we obtain a finite set $J_j\subseteq S(F_j)\setminus O_{j-1}$
and an $\F_{\ell_j}$-measurable simple function $G_j$ with values
in $X^*$ such that, pointwise,
\begin{align}
  &\|G_j\|\le4,\qquad G_j(e_v)=0
                   \quad\text{if }S_v\cap J_j=\varnothing,
                   \label{eq:vanish}\\
  &G_j(y_j)=\dist(y_j,X[O_{j-1}]).\notag
\end{align}
In particular, by \eqref{eq:first},
\begin{equation}\label{eq:lower}
                       \E\,G_j(y_j)>\delta-\varepsilon_j.
\end{equation}

We can now choose $n_{j+1}>\ell_j$ by Lemma~\ref{lem:avoid}
for $\bigcup_{i\le j}J_i$ and $\varepsilon_{j+1}$. On the other
hand, since $n_{j+1}>\ell_j>n_j$, the choice of $n_j$ gives a
simple function $z_j$ approximating $w_j$ such that, with
$H_j=\bigcup_{\omega\in\Omega}\supp z_j(\omega)$, we have
\begin{equation}\label{eq:second}
       \E\|w_j-z_j\|<\varepsilon_j,\qquad
       S(H_j)\cap\bigcup_{i<j}J_i=\varnothing.
\end{equation}
Notice that $S(H_j)$ may intersect $J_j$. Since $G_j$ is
$\F_{\ell_j}$-measurable and $\E_{\ell_j}w_j=0$, we obtain
\begin{equation}\label{eq:zero}
                  \E\,G_j(w_j)=0,\qquad
                  |\E\,G_j(z_j)|\le4\varepsilon_j.
\end{equation}
Put
\[
           D_j=S(F_j\cup H_j),\qquad O_j=O_{j-1}\cup D_j .
\]
This completes the inductive construction. The choice of
$n_{j+1}$ before that of $O_j$ is possible since
Lemma~\ref{lem:distance} applies to every initial index.

Let $i<j$ and $v\in D_i\cap D_j$. By \eqref{eq:first} and
\eqref{eq:second}, $S_v\subseteq D_j$ is disjoint from $J_i$.
Also $S_v\subseteq D_i\subseteq O_{j-1}$ is disjoint from $J_j$.
Thus $G_i(e_v)=G_j(e_v)=0$ by \eqref{eq:vanish}. Applying
Lemma~\ref{lem:common} pointwise to $D_1,\ldots,D_k$, and using
$y_j+z_j\in X[D_j]$, we get
\[
          \sum_{j=1}^k G_j(y_j+z_j)
          \le4\sqrt{2k}\norm{\sum_{j=1}^k(y_j+z_j)}.
\]
No measurability of the common extension is needed here. By
\eqref{eq:first} and \eqref{eq:second} we have
\[
 \E\norm{\sum_{j=1}^k(y_j+z_j)}
 \le \E\|M_{n_{k+1}}-M_{n_1}\|+2\sum_{j=1}^k\varepsilon_j
 \le 2K+2.
\]
Combining this with \eqref{eq:lower} and \eqref{eq:zero} gives
\[
                   k\delta-5\le4\sqrt{2k}\,(2K+2)
                   \qquad(k\in\N),
\]
a contradiction.

For completeness, let us see why this suffices for the RNP.
By \cite[Theorem~2.3]{pis}, if $X$ fails the RNP, there are a
nonempty bounded set $A\subset X$ and $\eta>0$ such that
\[
   x\in\overline{\operatorname{conv}}\{u\in A:\|u-x\|\ge\eta\}
                                         \qquad(x\in A).
\]
Starting with any point of $A$ as the constant value on $[0,1)$,
we construct a martingale on successive finite partitions into
intervals with Lebesgue measure. Suppose its value on an interval
at step $n\ge1$ is $x+e$ with $x\in A$, where initially $e=0$.
Choose a finite convex combination
$\sum_i\lambda_i u_i=x-r$ with $u_i\in A$, $\|u_i-x\|\ge\eta$
and $\|r\|<2^{-n-2}\eta$. Subdivide the interval in the proportions
$\lambda_i$ and take $u_i+e+r$ as the new values. Their average
is $x+e$. The corrections are bounded by the sum of the errors,
while every difference has norm at least $\eta-\|r\|>\eta/2$.
This contradicts the $L^1(X)$-convergence just proved.
\end{proof}

\section*{Acknowledgments}

The original draft was generated exclusively by ChatGPT, referred
to by the author as GPT-Astra 6.3, in response to a request to
determine whether the Radon--Nikod\'ym property implies the
existence of an equivalent locally uniformly rotund norm and to
look for a Banach space with the Radon--Nikod\'ym property
admitting no equivalent strictly convex norm.
The manuscript has so far undergone almost no human revision, and
the arguments have not been subjected to systematic independent
verification.

\end{document}